\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The spectrum of the 1-shuffle element in the Hecke algebra of type B}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\file}[1]{\texttt{#1}}

\title[The 1-shuffle element in the Hecke algebra of type B]{The spectrum of the 1-shuffle element in the Hecke algebra of type B}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Ogievetsky and Petrova introduced a 1-shuffle element $X_n$ in the Hecke algebra of type $B_n$ with parameters
$p$ and $q$. For $p=q=1$ it describes a card shuffle: the last card of a deck, in which cards can lie face up or
face down, is turned over or not and put back at any place. They found the spectrum of the left multiplication by
$X_n$ in this case. For general $p$ and $q$ they conjectured in 2017, from calculations for small $n$, that it
consists of the numbers $(p^2+q^{2(j-l)})(1+q^2+\dots+q^{2l-2})$ with $0\le l\le j\le n$ and $j\ne n-1$. We prove this
for all nonzero $p$ and $q$ in any field, and we find the multiplicities: the pair $(j,l)$ occurs as often as there
are signed permutations of $n$ letters with exactly $j$ letters that are fixed up to the sign, $l$ of them with the
sign $+$. The proof rests on four quadratic relations between $X_n$ and the 1-shuffle element $A_n$ of type $A$, in
which the other factors are $A_{n-1}$ and $X_{n-1}$. They lead to an induction on $n$ that makes both elements
triangular at the same time. The multiplicities can be read off at $p=q=1$, where the two elements split into
Tsetlin libraries.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The algebra and the shuffle element}

Let $K$ be a field, and let $p$ and $q$ be nonzero elements of $K$. For $n\ge1$ let $H_n$ be the associative
$K$-algebra with $1$ that is generated by $\tau,\sigma_1,\dots,\sigma_{n-1}$ with the relations
\begin{equation}\label{eq:relations}
\begin{gathered}
  \sigma_i\sigma_{i+1}\sigma_i=\sigma_{i+1}\sigma_i\sigma_{i+1}\quad(1\le i\le n-2),\qquad
  \sigma_i\sigma_j=\sigma_j\sigma_i\quad(|i-j|>1),\\
  \tau\sigma_1\tau\sigma_1=\sigma_1\tau\sigma_1\tau,\qquad
  \tau\sigma_i=\sigma_i\tau\quad(i>1),\\
  \sigma_i^2=(q-q^{-1})\,\sigma_i+1,\qquad(\tau-p)(\tau+p^{-1})=0 .
\end{gathered}
\end{equation}
This is the Hecke algebra of type $B_n$ with two parameters. It is also the cyclotomic Hecke algebra $H(2,1,n)$ of
Ariki and Koike \cite{AK} with the parameters $v_1=p$ and $v_2=-p^{-1}$. The last two relations show that all generators
are invertible. We put
\begin{equation}\label{eq:tau}
  \tau_1=\tau,\qquad\tau_i=\sigma_{i-1}^{-1}\,\tau_{i-1}\,\sigma_{i-1}\quad(2\le i\le n)
\end{equation}
and
\begin{align}
  A_n&=1+q\,\sigma_{n-1}+q^2\,\sigma_{n-2}\sigma_{n-1}+\dots+q^{n-1}\,\sigma_1\sigma_2\cdots\sigma_{n-1},\label{eq:A}\\
  X_n&=A_n\,(1+p\,\tau_n).\label{eq:X}
\end{align}
So $A_1=1$ and $X_1=1+p\tau$. The element $A_n$ is the 1-shuffle element of the Hecke algebra of type $A$, which is
generated by $\sigma_1,\dots,\sigma_{n-1}$. Ogievetsky and Petrova \cite[(12)]{OP} proposed $X_n$ as its analogue in type $B$. They
write it with the Cyrillic letter Sha, the upper index $(2)$ and the lower index $1,n-1;q,p$.

For $p=q=1$ the algebra $H_n$ is the group algebra of the group of signed permutations, and $X_n$ describes a card
shuffle: take the last card of a deck in which the cards can lie face up or face down, turn it over or leave it as it is,
and put it back at any of the $n$ places. The element $X_n$ is the sum of the $2n$ signed permutations that belong to
these moves. In the same way $A_n$ belongs to the shuffle in which the card is never turned over.

\subsection{The conjecture}

Throughout the paper we write $P=p^2$, $Q=q^2$ and
\[
  [j]=1+Q+Q^2+\dots+Q^{j-1}\quad(j\ge0),\qquad
  \lambda(j,l)=(P+Q^{j-l})\,[l]\quad(0\le l\le j).
\]
In particular $[0]=0$. Let $I_n$ be the set of all pairs $(j,l)$ of integers with $0\le l\le j\le n$ and $j\ne n-1$.

\begin{conjecture}[Ogievetsky and Petrova {\cite[Section 2]{OP}}]\label{conj}
The spectrum of the left multiplication by $X_n$ on $H_n$ consists of the values $\lambda(j,l)$ with $(j,l)\in I_n$.
\end{conjecture}

In \cite{OP} the parameters $p$ and $q$ are variables, and the values are written as $(p^2+q^{2(j-l)})\,q^{l-1}[l]_q$ with
$[l]_q=(q^l-q^{-l})/(q-q^{-1})$, so that $q^{l-1}[l]_q$ is our $[l]$. The pairs are given there by $l=0,1,\dots,n$ and
$j=l,l+1,\dots,n-2,n$. For $l=n-1$ and for $l=n$ only $j=n$ is left, so these are the pairs in $I_n$. The conjecture is based on
calculations in several representations of $H_n$ for small $n$.

\subsection{What was known}

Let $D_m$ be the number of permutations of $m$ letters that fix no letter. So $D_0=1$, $D_1=0$, $D_2=1$, $D_3=2$, and
$D_m>0$ for all $m\ne1$.

For $q=1$ the element $A_n$ lies in the group algebra of the symmetric group $S_n$. The eigenvalues of the left
multiplication by $A_n$ are $0,1,\dots,n-2,n$ (Wallach \cite{Wallach}), and $j$ occurs $\binom njD_{n-j}$ times, as often as there
are permutations with exactly $j$ fixed letters (Diaconis, Fill and Pitman \cite{DFP}, Phatarfod \cite{Phatarfod}). Lusztig
\cite{Lusztig} proved that in the Hecke algebra of type $A$ the eigenvalues of $A_n$ are the numbers $[j]$ with
$j=0,1,\dots,n-2,n$, with the same multiplicities. Isaev and Ogievetsky \cite[Sections 3.1 and 4]{IO} gave another proof,
which uses only computations in the algebra.

For $p=q=1$ the eigenvalues of $X_n$ are $0,2,4,\dots,2n$, and $2l$ occurs as often as there are signed permutations that fix
exactly $l$ letters. This is contained in a result of Britnell and Wildon \cite[Proposition 4.7]{BW}. Ogievetsky and Petrova
\cite[Theorem 3]{OP} proved it for all groups $G(m,1,n)$, where the signed permutations are the case $m=2$, and they showed that
$X_n$ is diagonalizable. Nakano, Sadahiro and Sakurai \cite[Theorem 1.1]{NSS} found the same eigenvalues and multiplicities again, for
the shuffle that moves the first card. For general $p$ and $q$ only the calculations behind Conjecture~\ref{conj} were known. The authors of \cite{OP} also
observed numerically for $n\le5$ that $0$, $\lambda(n,n-1)$ and $\lambda(n,n)$ have the same multiplicities as $0$, $2(n-1)$ and
$2n$ in the group, and that the other values do not behave like this. In a preprint of September 2026 Zhao
\cite[Section 1]{Zhao} still quotes the statement as a conjecture.

The closest other work that we know is by Ayyer, Brauner, de Gier and Schilling \cite{ABGS}. In the Hecke algebra of type $A$
they multiply the 1-shuffle element by an operator that gives every permutation a weight depending on its first letter, and they
find the spectrum, again with the numbers $D_m$ as multiplicities \cite[Theorem 2.8]{ABGS}. For $p=q=1$ our $X_n$ can be brought to
a similar form (Section~\ref{sec:mult}). We do not know how to do this in general, or how to derive one of the two results from the
other.

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $n\ge1$, and let $p$ and $q$ be nonzero elements of a field $K$.
\begin{enumerate}
\item[(a)] Let $M$ be a left $H_n$-module of finite dimension $d$ over $K$. There are subspaces
$0=M_0\subset M_1\subset\dots\subset M_d=M$ with $\dim M_i=i$ that are invariant under $A_n$ and $X_n$. For every $i\ge1$ there is a
pair $(j,l)\in I_n$ such that on $M_i/M_{i-1}$ the element $A_n$ acts as the number $[j]$ and $X_n$ as the number
$\lambda(j,l)$.
\item[(b)] Let $x$, $y$ and $z$ be variables. For the left multiplications by $A_n$ and $X_n$ on $H_n$ we have
\begin{equation}\label{eq:main}
\begin{gathered}
  \det(z-xA_n-yX_n)=\prod_{(j,l)\in I_n}\bigl(z-x[j]-y\lambda(j,l)\bigr)^{m(j,l)}\\
  \text{with}\qquad m(j,l)=\binom nj\binom jl\,2^{n-j}D_{n-j} .
\end{gathered}
\end{equation}
\end{enumerate}
\end{theorem}

For $x=0$ and $y=1$ the left side of \eqref{eq:main} is the characteristic polynomial of $X_n$, and all exponents on the right side
are positive, because $D_{n-j}>0$ for $j\ne n-1$. So the eigenvalues of the left multiplication by $X_n$ on $H_n$ are exactly the
numbers $\lambda(j,l)$ with $(j,l)\in I_n$. This proves Conjecture~\ref{conj}, for all nonzero $p$ and $q$ in any field.

The numbers $m(j,l)$ are algebraic multiplicities. If several pairs give the same value, their numbers have to be added. This
always happens for $l=0$, because $\lambda(j,0)=0$ for all $j$. If $p$ and $q$ are variables, then the values $\lambda(j,l)$ with
$l\ge1$ are different from each other and from $0$. In this case $X_n$ has $n(n-1)/2+2$ different eigenvalues, $\lambda(j,l)$
with $l\ge1$ has the multiplicity $m(j,l)$, and $0$ has the multiplicity $m(0,0)+m(1,0)+\dots+m(n-2,0)+m(n,0)$. For example,
$X_3$ has the eigenvalues $P+1$, $P+Q^2$, $(P+Q)[2]$ and $(P+1)[3]$ with the multiplicities $12$, $3$, $3$ and $1$, and the
eigenvalue $0$ with the multiplicity $16+12+1=29$. These numbers add up to $48$, the dimension of $H_3$.

The number $m(j,l)$ has a simple meaning. A signed permutation $w$ of $1,\dots,n$ is a permutation together with a sign for every
letter, so $w(i)=\pm k$. There are exactly $m(j,l)$ of them with $w(i)=\pm i$ for exactly $j$ letters $i$ and $w(i)=i$ for exactly
$l$ of these: we choose the $j$ letters and the $l$ letters among them, permute the other $n-j$ letters without a fixed letter, and
give them arbitrary signs. So the sum of $m(j,l)$ over all $j$ is the number of signed permutations that fix exactly $l$ letters,
which is the multiplicity of $2l$ for $p=q=1$. For general $p$ and $q$ the eigenvalue $2l$ splits into the values $\lambda(j,l)$ with
$j=l,l+1,\dots,n-2,n$. This is a single value for $l=n-1$ and $l=n$, and also for $l=0$, where all of them are $0$, but not for
$1\le l\le n-2$. This explains what the authors of \cite{OP} observed.

\subsection{The idea of the proof}

In type $A$ everything follows by induction from the relation $A_n^2=A_n+Q\,A_nA_{n-1}$, and for $p=q=1$ there is the similar
relation $X_n^2=X_n(2+X_{n-1})$, see \cite[(7)]{OP}. For general $q$ the square of $X_n$ also contains terms with $A_n$ and
$A_{n-1}$, so we treat $A_n$ and $X_n$ together. The relations in Section~\ref{sec:four} express their four products through
$A_n$, $X_n$ and products with $A_{n-1}$ and $X_{n-1}$ on the right. In Section~\ref{sec:induction} they lead to an induction on
$n$ and to a $2\times2$ matrix of numbers for every pair $(j,l)\in I_{n-1}$, which has the eigenvalues $\lambda(j+1,l+1)$ and
$\lambda(j+1,l)$. The multiplicities can be read off at $p=q=1$, an argument that Lusztig \cite[Section 6]{Lusztig} used in type
$A$. In Section~\ref{sec:mult} we get them from the spectrum of the Tsetlin library, a shuffle in which every card has a weight.

\section{Four relations}\label{sec:four}

Let $n\ge2$. In this section and in the next one we write
\[
  A=A_n,\quad X=X_n,\quad A'=A_{n-1},\quad X'=X_{n-1},\quad s=\sigma_{n-1},\quad a=\tau_{n-1},\quad b=\tau_n,\quad Z=AA' .
\]
The elements $A'$ and $X'$ of $H_n$ are given by \eqref{eq:A} and \eqref{eq:X} with $n-1$ in place of $n$. They are built from
$\tau,\sigma_1,\dots,\sigma_{n-2}$. By definition $b=s^{-1}as$, $X=A(1+pb)$ and $X'=A'(1+pa)$.

\begin{lemma}\label{lem:prep}
For every $n\ge2$ the following equations hold in $H_n$.
\begin{enumerate}
\item[(i)] $A=1+q\,A's$.
\item[(ii)] $Zs=q\,Z$, and hence $Zs^{-1}=q^{-1}Z$.
\item[(iii)] $b$ commutes with $\sigma_1,\dots,\sigma_{n-2}$, and hence with $A'$.
\item[(iv)] $asas=sasa$.
\item[(v)] $as=sb$, \ $bs=(q-q^{-1})\,b+s^{-1}a$ \ and \ $bsb=sba$.
\item[(vi)] $(1+pa)^2=(1+P)(1+pa)$ \ and \ $(1+pb)^2=(1+P)(1+pb)$.
\item[(vii)] $XA'=Z(1+pb)$, \ $AX'=Z(1+pa)$ \ and \ $XX'=Z(1+pb)(1+pa)$. Hence $p\,Zb=XA'-Z$ and $p\,Za=AX'-Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) All terms of \eqref{eq:A} except the first one end with $q\,\sigma_{n-1}=qs$. If we take out this factor, $A'$ remains.

(ii) We use induction on $n$. From $s^2=(q-q^{-1})s+1$ we get $(1+qs)\,s=s+(q^2-1)\,s+q=q\,(1+qs)$. For $n=2$ this is the claim,
since then $Z=A_2A_1=1+q\sigma_1$. Let $n\ge3$, and put $r=\sigma_{n-2}$, $A''=A_{n-2}$ and $Z'=A'A''$. By induction $Z'r=qZ'$. By (i),
for $n$ and for $n-1$, and because $s$ commutes with $A''$, we have
\[
  Z=(1+q\,A's)A'=A'+q\,A's\,(1+q\,A''r)=A'(1+qs)+q^2\,Z'sr .
\]
We multiply this by $s$ from the right. As we have just seen, $A'(1+qs)s=q\,A'(1+qs)$. For the second term we have
$Z'srs=Z'rsr=q\,Z'sr$. Together this gives $Zs=qZ$.

(iii) Let $d=\sigma_1\sigma_2\cdots\sigma_{n-1}$. For $1\le i\le n-2$ we have
\begin{equation}\label{eq:d}
  d\,\sigma_i=\sigma_1\cdots\sigma_{i-1}(\sigma_i\sigma_{i+1}\sigma_i)\sigma_{i+2}\cdots\sigma_{n-1}
  =\sigma_1\cdots\sigma_{i-1}(\sigma_{i+1}\sigma_i\sigma_{i+1})\sigma_{i+2}\cdots\sigma_{n-1}=\sigma_{i+1}\,d .
\end{equation}
By \eqref{eq:tau} we have $b=d^{-1}\tau d$. Since $\tau$ commutes with $\sigma_{i+1}$, we get
$b\,\sigma_i=d^{-1}\tau\sigma_{i+1}d=d^{-1}\sigma_{i+1}\tau d=\sigma_i\,b$.

(iv) Let $c=\sigma_1\cdots\sigma_{n-2}$ and $h=\sigma_2\cdots\sigma_{n-1}$, with $c=h=1$ for $n=2$. Then $a=c^{-1}\tau c$ and
$cs=d=\sigma_1h$. Put $g=hc$. Since $h$ commutes with $\tau$, we have $gag^{-1}=h\tau h^{-1}=\tau$. By \eqref{eq:d} we have $hd=dc$, and
so $gs=hcs=hd=dc=\sigma_1hc=\sigma_1g$, that is $gsg^{-1}=\sigma_1$. So the conjugation by $g$ turns the equation $asas=sasa$ into
the relation $\tau\sigma_1\tau\sigma_1=\sigma_1\tau\sigma_1\tau$ of $H_n$.

(v) The first equation is the definition of $b$. It gives
$bs=s^{-1}as^2=s^{-1}a\bigl((q-q^{-1})s+1\bigr)=(q-q^{-1})\,b+s^{-1}a$. We also use it to write the two sides of (iv) as
$asas=sbsb$ and $sasa=ssba$. So $bsb=sba$.

(vi) The last relation in \eqref{eq:relations} says that $\tau^2=(p-p^{-1})\tau+1$. Therefore
$(1+p\tau)^2=1+2p\tau+p(P-1)\tau+P=(1+P)(1+p\tau)$. The elements $a$ and $b$ are conjugates of $\tau$.

(vii) By (iii), $XA'=A(1+pb)A'=AA'(1+pb)$ and $XX'=A(1+pb)A'(1+pa)=AA'(1+pb)(1+pa)$. The equation $AX'=AA'(1+pa)$ is clear.
\end{proof}

\begin{proposition}\label{prop:four}
For $n\ge2$ we have
\begin{align}
  A^2&=A+Q\,AA',\label{eq:AA}\\
  AX&=X+Q\,XA',\label{eq:AX}\\
  XA&=X+(Q-1)\,XA'+AX',\label{eq:XA}\\
  X^2&=(1+P)\,X+Q\,XX'+(Q-1)\,(XA'-AX').\label{eq:XX}
\end{align}
\end{proposition}

\begin{proof}
The numbers (i) to (vii) refer to Lemma~\ref{lem:prep}. By (i) and (ii) we have $A^2=A(1+q\,A's)=A+q\,Zs=A+QZ$, which is
\eqref{eq:AA}. We multiply this by $1+pb$ from the right. By (vii) we get $AX=X+QZ(1+pb)=X+Q\,XA'$, which is \eqref{eq:AX}.

For \eqref{eq:XA} we use (i), (vii) and (ii) and get $XA=X(1+q\,A's)=X+q\,Z(1+pb)s=X+QZ+qp\,Zbs$. By (v) and (ii) we have
$Zbs=(q-q^{-1})Zb+Zs^{-1}a=(q-q^{-1})Zb+q^{-1}Za$. So (vii) gives
\[
  qp\,Zbs=(Q-1)\,p\,Zb+p\,Za=(Q-1)(XA'-Z)+(AX'-Z).
\]
In the sum the terms with $Z$ cancel, and \eqref{eq:XA} follows.

For \eqref{eq:XX} we note that $s(1+pb)=(1+pa)s$ by (v). With (i) this gives
$X=(1+q\,A's)(1+pb)=(1+pb)+q\,A'(1+pa)s=(1+pb)+q\,X's$. We multiply by $X$ from the left. Since $X(1+pb)=A(1+pb)^2=(1+P)X$ by (vi), we get
$X^2=(1+P)X+q\,XX's$. By (vii) we have $XX's=Z(1+pb)(1+pa)s=Z(1+pb+pa+P\,ba)s$. By (ii) and (v) the four parts of this are
\begin{align*}
  Zs&=q\,Z, & Zbs&=(q-q^{-1})\,Zb+q^{-1}Za,\\
  Zas&=Zsb=q\,Zb, & Zbas&=Zbsb=Zsba=q\,Zba .
\end{align*}
So we get
\[
  XX's=q\,Z(1+pb+pa+P\,ba)+(q-q^{-1})\,p\,Z(b-a)=q\,XX'+(q-q^{-1})(XA'-AX'),
\]
where the last step uses (vii). If we insert this into $X^2=(1+P)X+q\,XX's$, we obtain \eqref{eq:XX}.
\end{proof}

Relation \eqref{eq:AA} is known, it is contained in \cite[(61)]{IO}. For $p=q=1$ relation \eqref{eq:XX} is \cite[(7)]{OP} for $m=2$.
We have not found \eqref{eq:AX}, \eqref{eq:XA} and \eqref{eq:XX} for general $q$ in the literature. The first two of them show that
$AX-XA=XA'-AX'=p\,Z(b-a)$. So in general $A$ and $X$ do not commute.

\section{The induction}\label{sec:induction}

\begin{lemma}\label{lem:matrix}
Let $0\le l\le j$ be integers and $t=\lambda(j,l)$. The characteristic polynomial of the matrix
\[
  N=\begin{pmatrix}t&(1-Q)\,t\\ Q^j&P+Q^j+Q\,t\end{pmatrix}
\]
is $\bigl(z-\lambda(j+1,l+1)\bigr)\bigl(z-\lambda(j+1,l)\bigr)$.
\end{lemma}

\begin{proof}
Let $k=j-l$. Then $t=(P+Q^k)[l]$, $\lambda(j+1,l+1)=(P+Q^k)[l+1]$ and $\lambda(j+1,l)=(P+Q^{k+1})[l]$. We use that
$[l+1]=1+Q[l]$ and $[l+1]=[l]+Q^l$. The trace of $N$ is $P+Q^j+(1+Q)t$, and
\begin{align*}
  \lambda(j+1,l+1)+\lambda(j+1,l)&=P\bigl([l+1]+[l]\bigr)+Q^k\bigl([l+1]+Q[l]\bigr)\\
  &=P\bigl(1+(1+Q)[l]\bigr)+Q^k\bigl(Q^l+(1+Q)[l]\bigr)=P+Q^j+(1+Q)\,t .
\end{align*}
The determinant of $N$ is $t\,(P+Q^j+Qt)-(1-Q)\,t\,Q^j=t\,(P+Q^{j+1}+Qt)$, and
\begin{align*}
  \lambda(j+1,l+1)\,\lambda(j+1,l)&=t\,(P+Q^{k+1})\,[l+1]=t\,\bigl(P(1+Q[l])+Q^{k+1}([l]+Q^l)\bigr)\\
  &=t\,\bigl(P+Q^{j+1}+Q\,(P+Q^k)[l]\bigr)=t\,(P+Q^{j+1}+Qt). \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
We use induction on $n$. For $n=1$ we have $A_1=1$ and $X_1=1+p\tau$. By the last relation in \eqref{eq:relations} the eigenvalues of
$\tau$ on $M$ are among $p$ and $-p^{-1}$, which lie in $K$. So there is a chain of subspaces $M_i$ with $\dim M_i=i$ that are
invariant under $\tau$. If $\tau$ acts on $M_i/M_{i-1}$ as $p$, then $X_1$ acts as $1+P=\lambda(1,1)$, and if $\tau$ acts as
$-p^{-1}$, then $X_1$ acts as $0=\lambda(1,0)$. In both cases $A_1$ acts as $1=[1]$. The pairs $(1,1)$ and $(1,0)$ belong to $I_1$.

Now let $n\ge2$. We use the notation of Section~\ref{sec:four}. The homomorphism from $H_{n-1}$ to $H_n$ that sends every generator to
the generator with the same name makes $M$ a module over $H_{n-1}$, on which $A_{n-1}$ and $X_{n-1}$ act as $A'$ and $X'$.

\emph{The quotient $M/AM$.} Since $X=A(1+pb)$, we have $XM\subset AM$. So $AM$ is invariant under $A$ and $X$, and both elements act as
$0$ on $M/AM$. Hence we can take any chain of subspaces between $AM$ and $M$. On its quotients $A$ acts as $[0]=0$ and $X$ as
$\lambda(0,0)=0$, and $(0,0)$ belongs to $I_n$, because $n\ge2$.

\emph{The subspace $AM$.} The linear map
\[
  \Phi:M\oplus M\to AM,\qquad\Phi(u,v)=Au+Xv,
\]
is onto. By Proposition~\ref{prop:four} we have
\begin{align*}
  A\,\Phi(u,v)&=\Phi\bigl((1+QA')u,\ (1+QA')v\bigr),\\
  X\,\Phi(u,v)&=\Phi\bigl(X'u-(Q-1)X'v,\ \ (1+(Q-1)A')u+(1+P+QX'+(Q-1)A')v\bigr).
\end{align*}
Let $\widehat A$ and $\widehat X$ be the linear maps on $M\oplus M$ that send $(u,v)$ to the two pairs on the right side. So
$A\,\Phi=\Phi\widehat A$ and $X\,\Phi=\Phi\widehat X$.

By induction there are subspaces $0=F_0\subset F_1\subset\dots\subset F_d=M$ with $\dim F_i=i$ that are invariant under $A'$ and $X'$, and
for every $i\ge1$ there is a pair $(j,l)\in I_{n-1}$ such that $A'$ and $X'$ act on $F_i/F_{i-1}$ as $[j]$ and $t=\lambda(j,l)$. Then
$F_i\oplus F_i$ is invariant under $\widehat A$ and $\widehat X$, and the quotient of $F_i\oplus F_i$ by $F_{i-1}\oplus F_{i-1}$ has dimension
$2$. On this quotient $\widehat A$ acts as the number $1+Q[j]=[j+1]$. Since $1+(Q-1)[j]=Q^j$, the map $\widehat X$ acts on it as the matrix $N$
of Lemma~\ref{lem:matrix}, whose eigenvalues lie in $K$. So the quotient contains an invariant line, on which $\widehat X$ acts as one of the two
numbers $\lambda(j+1,l+1)$ and $\lambda(j+1,l)$, and modulo this line it acts as the other one. If we do this for every $i$, we get subspaces
$0=G_0\subset G_1\subset\dots\subset G_{2d}=M\oplus M$ with $\dim G_i=i$ that are invariant under $\widehat A$ and $\widehat X$. On every
quotient $G_i/G_{i-1}$ the two maps act as $[j+1]$ and $\lambda(j+1,l+1)$, or as $[j+1]$ and $\lambda(j+1,l)$, for some $(j,l)\in I_{n-1}$.

The subspaces $\Phi(G_i)$ are invariant under $A$ and $X$, and they form a chain from $0$ to $AM$. The space
$\Phi(G_i)/\Phi(G_{i-1})$ is an image of $G_i/G_{i-1}$. So its dimension is $0$ or $1$, and if it is $1$, then $A$ and $X$ act on it as the
same two numbers as $\widehat A$ and $\widehat X$ on $G_i/G_{i-1}$. If we leave out repetitions, we get a chain for $AM$ of the required kind,
in which some of these pairs of numbers occur. The new pairs $(j+1,l+1)$ and $(j+1,l)$ belong to $I_n$, because $0\le l\le j\le n-1$ and
$j\ne n-2$ imply $0\le l<l+1\le j+1\le n$ and $j+1\ne n-1$.
\end{proof}

\section{The multiplicities}\label{sec:mult}

\subsection{Reduction to signed permutations}

Let $B_n$ be the group of signed permutations, that is of all permutations $w$ of $\{\pm1,\dots,\pm n\}$ with $w(-i)=-w(i)$ for all
$i$. Let $s_i\in B_n$ exchange $i$ and $i+1$, and so also $-i$ and $-i-1$, and let $t_i\in B_n$ exchange $i$ and $-i$, while all other
numbers stay fixed. The elements $s_1,\dots,s_{n-1}$ generate the symmetric group $S_n\subset B_n$, and $gt_ig^{-1}=t_{g(i)}$ for
$g\in S_n$. Together with $t_1$ they generate $B_n$ as a Coxeter group.

For a moment let $p$ and $q$ be variables and $R=\ZZ[p,p^{-1},q,q^{-1}]$. The generators and relations \eqref{eq:relations} define an
algebra over $R$, which is a free $R$-module with a basis $T_w$, $w\in B_n$, see \cite{AK} and \cite[Section 7.1]{Humphreys}. If we insert
nonzero elements of a field $K$ for $p$ and $q$, we get the algebra $H_n$ over $K$. If we insert $p=q=1$, we get the group ring
$\ZZ[B_n]$. Then $\sigma_i$ becomes $s_i$, $\tau$ becomes $t_1$, and $\tau_i$ becomes $s_{i-1}\cdots s_1t_1s_1\cdots s_{i-1}=t_i$.
Both sides of \eqref{eq:main} are polynomials in $x$, $y$ and $z$ with coefficients in $R$. So it is enough to prove \eqref{eq:main} for
variables $p$ and $q$.

By part (a), applied to the field $\QQ(p,q)$ and the module $M=H_n$, there is a basis of $H_n$ in which the left multiplications by $A_n$ and
$X_n$ are triangular, and in which the diagonal entries of the two matrices at the same place are $[j]$ and $\lambda(j,l)$ for some
$(j,l)\in I_n$. So there are integers $\mu(j,l)\ge0$ with
\begin{equation}\label{eq:mu}
  \det(z-xA_n-yX_n)=\prod_{(j,l)\in I_n}\bigl(z-x[j]-y\lambda(j,l)\bigr)^{\mu(j,l)} .
\end{equation}
Now we insert $p=q=1$. Then $[j]$ becomes $j$, and $\lambda(j,l)$ becomes $2l$. The polynomials $z-jx-2ly$ in $\QQ[x,y,z]$ are irreducible and
different from each other for different pairs $(j,l)$. The factorization in $\QQ[x,y,z]$ is unique, so the numbers $\mu(j,l)$ are determined by
the determinant for $p=q=1$. This is where it helps that we consider $A_n$ and $X_n$ together: for $x=0$ we could not distinguish the pairs
with the same $l$.

\subsection{The Tsetlin library}

Let $w_1,\dots,w_n$ be elements of a commutative ring, which we call weights. For an arrangement $h$ of the letters $1,\dots,n$ in a row let
$h^{(c)}$ be the arrangement that we get if we move the letter $c$ to the last place. The \emph{Tsetlin library} with these weights is the linear
map $T$ on the free module with the $n!$ arrangements as basis that is given by $T(h)=\sum_{c=1}^nw_c\,h^{(c)}$. If the weights are probabilities,
this is a Markov chain: one of $n$ books on a shelf is taken out, the book $c$ with probability $w_c$, and put back at the end.

\begin{lemma}\label{lem:library}
For $U\subset\{1,\dots,n\}$ let $w(U)=\sum_{c\in U}w_c$. Then
\[
  \det(z-T)=\prod_{U\subset\{1,\dots,n\}}\bigl(z-w(U)\bigr)^{D_{n-|U|}} .
\]
\end{lemma}

For probabilities this is due to Donnelly \cite{Donnelly}, Kapoor and Reingold \cite{KR} and Phatarfod \cite{Phatarfod}, see also
\cite{BHR}. Both sides are polynomials in $z$ and the weights, homogeneous of degree $n!$, so the lemma then holds for all weights.
It is also a special case of a theorem of Brown \cite[Theorem 4]{Brown}, which allows arbitrary weights in a field. We include a short proof.

\begin{proof}
Both sides are polynomials in $z$ and the weights with integer coefficients. So we may assume that the weights are variables and work over
the field $\QQ(w_1,\dots,w_n)$. Let $r\ge0$. Then $T^r(h)$ is a sum over all words $c_1c_2\cdots c_r$ in the letters $1,\dots,n$. The term of
such a word is $w_{c_1}w_{c_2}\cdots w_{c_r}$ times the arrangement that we get from $h$ if we move $c_1$ to the last place, then $c_2$, and
so on. Let $V$ be the set of the letters that occur in the word. In the new arrangement the letters outside of $V$ come first, in the same
order as in $h$. The letters of $V$ follow, in the order of their last occurrences in the word. So the word leads from $h$ back to $h$ if and
only if the letters of $V$ stand at the end of $h$ in this order. This is the case for exactly $(n-|V|)!$ arrangements $h$. By inclusion and
exclusion, the sum of $w_{c_1}\cdots w_{c_r}$ over all words of length $r$ in which exactly the letters of $V$ occur is
$\sum_{U\subset V}(-1)^{|V|-|U|}w(U)^r$. Therefore the trace of $T^r$ is
\begin{align*}
  \sum_V(n-|V|)!\sum_{U\subset V}(-1)^{|V|-|U|}\,w(U)^r
  &=\sum_Uw(U)^r\sum_{i=0}^{n-|U|}(-1)^i\binom{n-|U|}i\,(n-|U|-i)!\\
  &=\sum_UD_{n-|U|}\,w(U)^r .
\end{align*}
Here $i$ stands for $|V|-|U|$, and the last step is the usual formula for $D_m$. So for every $r\ge0$ the trace of $T^r$ is the sum of
the $r$th powers of the roots of the right side of the lemma. In characteristic $0$ these sums determine the characteristic polynomial.
\end{proof}

\subsection{The proof of part (b)}

Let $p=q=1$. We compute the characteristic polynomial of $xA_n+yX_n$ on $\QQ[B_n]$. For $S\subset\{1,\dots,n\}$ let
\[
  e_S=\prod_{i\in S}\frac{1-t_i}2\,\prod_{i\notin S}\frac{1+t_i}2 .
\]
The $t_i$ commute with each other, and $t_i^2=1$. So the elements $e_S$ are idempotents with the sum $1$, the product of two different ones is
$0$, and we have $t_ie_S=-e_S$ for $i\in S$ and $t_ie_S=e_S$ for $i\notin S$. Hence $\QQ[B_n]$ is the direct sum of the $2^n$ left ideals
$\QQ[B_n]e_S$. Every element of $B_n$ is a product of an element of $S_n$ and some of the $t_i$. So $\QQ[B_n]e_S$ is spanned by the $n!$
elements $ge_S$ with $g\in S_n$. Since $B_n$ has $2^nn!$ elements, these elements are a basis of $\QQ[B_n]e_S$.

Let $w_c=x$ for $c\in S$ and $w_c=x+2y$ for $c\notin S$. Let $g\in S_n$ and $c=g^{-1}(n)$. Then $t_ng=gt_c$, and so
\begin{equation}\label{eq:weights}
  (xA_n+yX_n)\,ge_S=A_n\,(x+y+y\,t_n)\,ge_S=w_c\,A_n\,ge_S .
\end{equation}
Moreover $A_n=\gamma_1+\gamma_2+\dots+\gamma_n$ with $\gamma_k=s_ks_{k+1}\cdots s_{n-1}$ and $\gamma_n=1$. The permutation $\gamma_k$ sends $n$ to $k$,
and $m$ to $m+1$ for $k\le m<n$, and it fixes the numbers below $k$. We describe $g$ by the arrangement
$g^{-1}(1),g^{-1}(2),\dots,g^{-1}(n)$. Its last letter is $c$, and the arrangement of $\gamma_kg$ arises from it if we move this letter to the
place $k$.

So the map \eqref{eq:weights} sends an arrangement $h$ with the last letter $c$ to $w_c$ times the sum of the $n$ arrangements that arise from $h$
if we move $c$ to any place. If $h'$ is one of them, then $h$ arises from $h'$ if we move $c$ to the last place. Hence the transposed matrix is the
matrix of the Tsetlin library with the weights $w_1,\dots,w_n$. By Lemma~\ref{lem:library} the characteristic polynomial of $xA_n+yX_n$ on
$\QQ[B_n]e_S$ is
\[
  \prod_{U\subset\{1,\dots,n\}}\bigl(z-w(U)\bigr)^{D_{n-|U|}}\qquad\text{with}\qquad w(U)=|U|\,x+2\,|U\setminus S|\,y .
\]
Now we multiply over all $S$ and count the pairs $(S,U)$ with $|U|=j$ and $|U\setminus S|=l$. There are $\binom nj$ choices for $U$, then
$\binom jl$ choices for $U\setminus S$, and $2^{n-j}$ choices for the elements of $S$ outside of $U$. So for $p=q=1$ the left side of \eqref{eq:mu} is
the product of the polynomials $(z-jx-2ly)^{m(j,l)}$ over all $0\le l\le j\le n$. The factors with $j=n-1$ are $1$, because $D_1=0$. Hence
$\mu(j,l)=m(j,l)$ for all $(j,l)\in I_n$, and \eqref{eq:mu} becomes \eqref{eq:main}. This completes the proof of Theorem~\ref{thm:main}. \qed

\section{Programs}\label{sec:programs}

Two programs in Python accompany this paper as ancillary files. They need no other packages, share no code, and run for less than a minute
each. They test the statements for small $n$, and the proofs do not use them. Except for some tests with whole numbers and fractions they
compute modulo the prime $2^{61}-1$ with random parameters, and they test an identity between operators on a random vector.

The program \file{verify.py} knows only the definitions \eqref{eq:relations} to \eqref{eq:X}. It lets the generators act from the left on the basis
$T_w$ of $H_n$. For $n\le5$, up to the dimension $3840$, it tests the relations \eqref{eq:relations}, all formulas of Lemma~\ref{lem:prep} and
Proposition~\ref{prop:four}. For $n\le4$ it tests the identity \eqref{eq:main} at a random point, and for $n\le3$ also for $p=q=1$ and for a $Q$
that is a root of unity. For $n\le5$ it applies the operators $X_n-\lambda$, for all different values $\lambda$ of Conjecture~\ref{conj} except one,
to a random vector and finds that the result is an eigenvector of $X_n$ for the value that was left out.

The program \file{second\_check.py} checks the trace and the determinant in Lemma~\ref{lem:matrix} for $j\le12$ with exact fractions, and
Lemma~\ref{lem:library} for up to five letters, also with weights that are equal, zero or negative. For $p=q=1$ it counts the signed permutations that
belong to $m(j,l)$ one by one for $n\le6$, and it checks \eqref{eq:weights} for $n\le4$. For random $p$ and $q$ and for $n\le7$ it builds all simple
modules of $H_n$ in seminormal form, see \cite{AK}. Since $H_n$ contains every simple module as often as its dimension says, they give the determinant
in \eqref{eq:main}, which is compared with the right side at a random point. The last part belongs to the second question below.

\section{Open questions}\label{sec:open}

\emph{Is $X_n$ diagonalizable?} Theorem~\ref{thm:main} says nothing about the dimensions of the eigenspaces. For $p=q=1$ the left multiplication by
$X_n$ on $H_n$ is diagonalizable \cite[Theorem 3]{OP}. The proof works whenever $Q=1$, $P\ne-1$ and $K$ has characteristic $0$: by \eqref{eq:XX} we
then have $X_n(X_n-1-P)=X_nX_{n-1}$, and by induction the product of all $X_n-i(1+P)$ with $0\le i\le n$ is $0$. For special parameters it can fail: if
$P=-1$, then $X_1\ne0$ and $X_1^2=0$. We do not know what happens if $p$ and $q$ are variables. The computations suggest that $X_n$ is diagonalizable:
for random $p$ and $q$ modulo $2^{61}-1$ the product of the $X_n-\lambda$ over all different eigenvalues $\lambda$ was $0$ on $H_n$ for $n\le5$, and on
all simple modules of $H_n$ for $n\le7$.

\emph{What happens for more parameters?} In \cite{OP} the 1-shuffle elements are defined for all groups $G(m,1,n)$, but a deformation is
proposed only for $m=2$. Let $v_1,\dots,v_m$ be different nonzero elements of $K$, and let $H(m,1,n)$ be the algebra with the relations
\eqref{eq:relations} in which the last one is replaced by $(\tau-v_1)(\tau-v_2)\cdots(\tau-v_m)=0$. We define $\tau_n$ and $A_n$ as before and
consider the element $A_nf(\tau_n)$ for a polynomial $f$ in one variable. Our calculations suggest that its eigenvalues on $H(m,1,n)$ are the numbers
\begin{equation}\label{eq:general}
  \sum_{k=1}^mf(v_k)\,[j_k]\prod_{i\ne k}\frac{v_k-Q^{j_i}v_i}{v_k-v_i}
\end{equation}
for all integers $j_1,\dots,j_m\ge0$ whose sum $j$ satisfies $j\le n$ and $j\ne n-1$, and that such a tuple occurs
$\frac{n!}{j_1!\cdots j_m!\,(n-j)!}\,m^{n-j}D_{n-j}$ times. For $m=2$, $v_1=p$, $v_2=-p^{-1}$ and $f(t)=1+pt$ this is Theorem~\ref{thm:main}, with
$l=j_1$ and $j-l=j_2$. If $f(v_1)=m$ and $f(v_k)=0$ for $k\ge2$, then $A_nf(\tau_n)$ is a deformation of the 1-shuffle element of $G(m,1,n)$. The
program \file{second\_check.py} tests \eqref{eq:general} with these multiplicities, for random parameters and random values of $f$, for $n\le5$ if
$m=3$, for $n\le4$ if $m=4$, and for $n\le3$ if $m=5$. Is the formula true for all $m$ and $n$?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}